\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Admissible sets in short intervals and extremal sums of the Möbius function},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\pmone}{\{-1,1\}}
\newcommand{\cB}{\mathcal B}
\newcommand{\res}{\mathfrak S}
\newcommand{\loglog}{\log\log}
\newcommand{\pr}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\begin{document}
\begin{center}
{\LARGE\bfseries Admissible sets in short intervals\\[3pt]
and extremal sums of the M\"obius function\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
How large can a sum of the M\"obius function over $n$ consecutive
integers be if the starting point is unrestricted?
By Vojdanovski's theorem on Chowla correlations, the maximum
equals the largest size $A(n)$ of a subset of $[1,n]$
missing a residue class modulo every prime square.
We prove
\[
 \sqrt{\frac{n}{\log n\,\log\log n}}
 \ \ll\ A(n)-\frac{6n}{\pi^2}\
 \ll\ \frac{n^{2/3}}{(\log n)^{4/3}}.
\]
A covering argument shows when the larger prime squares
impose no further restriction.
Two successive removals give a recurrence with a rounding
cost of one per pair of moduli.
We also prove the prediction of van Doorn and Tao that
$A(n)$ exceeds the number of squarefree integers in $[1,n]$
for every $n\ge18$. For every $n\ge25$ one can retain
all these integers and add a prime square. Both thresholds
are sharp.

The logarithm of the number of inclusion-maximal sets has
order $\sqrt{n\log\log n/\log n}$, as does the logarithm
of the reciprocal of their least frequency. We determine the
order of the number of sites added by every maximal extension
of a typical squarefree pattern. The asymptotic estimates
extend to pairwise coprime moduli with a regularly varying
counting function of index strictly between zero and one.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.29em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Where can a long sum be largest?}\label{sec:question}

At most twelve of sixteen consecutive integers can be
squarefree, since four are multiples of four. The prime
$3$ need not cost us another place. In $[1,16]$ we can
exclude $8\bmod9$ instead of $0\bmod9$. Its only representative
is already a multiple of four. Every larger prime square
exceeds the length, so we are left with twelve positions
that can be simultaneously squarefree after translation.
We can even arrange that all twelve M\"obius values are $+1$.

For $n\ge1$ let $I_n=\{0,\ldots,n-1\}$. A subset of $I_n$
is \emph{admissible} if it misses at least one residue class
modulo $p^2$ for each prime $p$. Put
\[
 A(n)=\max\{\card J:J\subseteq I_n\text{ is admissible}\},
 \qquad \rho=\frac6{\pi^2}.
\]
Erd\H{o}s \cite[p.~180]{E81} asked how accurately one
can estimate $A(n)$. This is also a problem about the
largest possible number of squarefree integers in a short
interval. A prescribed finite set of positions can be
simultaneously squarefree with positive density of starting
points exactly when it is admissible. The corresponding
statement with arbitrary prescribed nonzero M\"obius signs
now follows from Vojdanovski \cite[Theorem~1]{V}.
We include the argument with the frequency formula in
Section~\ref{sec:signs}.

\begin{thm}\label{th:squares}
For either sign $\sigma\in\pmone$ and every $n\ge1$,
\begin{equation}\label{eq:maximum}
 \max_{a\ge1}\sum_{j\in I_n}\sigma\mu(a+j)
 =\max_{a\ge1}\sum_{j\in I_n}\mu(a+j)^2=A(n).
\end{equation}
The maxima are over integer starting points. Each is
attained on a set of positive natural density. As $n\to\infty$,
\begin{align}
 A(n)-\rho n&\ge
  (\sqrt{2\rho}-o(1))\sqrt{\frac{n}{\log n\,\loglog n}},
                              \label{eq:lo}\\
 A(n)-\rho n&\le
  \left(\frac32(9\rho)^{2/3}+o(1)\right)
          \frac{n^{2/3}}{(\log n)^{4/3}}. \label{eq:hi}
\end{align}
\end{thm}

The estimates for $A(n)$ are independent of the theorem
on Chowla correlations. Van Doorn and Tao \cite[Theorem~9]{VT}
proved
\[
 \sqrt n/\log n\ll A(n)-\rho n\ll n^{4/5},
\]
in particular settling the question of eventual strict
inequality with the number of squarefree integers up to $n$.
There is also a uniform $O(n^{2/3})$ upper bound
for the excess by Selberg's sieve, as explained by
Helfgott \cite{HA}. The saving in~\eqref{eq:hi}
over this bound is a factor of $(\log n)^{4/3}$. The explicit estimates of Cohen and
Dress \cite[Theorems~1 and~2]{CD} involve the starting
point as well as the length. Here the starting point is
unrestricted. The gain in~\eqref{eq:lo} over the
lower bound in \cite{VT} has order
$\sqrt{\log n/\loglog n}$.

\subsect{How early does the strict inequality start?}
Let $S_n$ consist of the squarefree integers in $[1,n]$
and write $R(n)=\card{S_n}$. After their Theorem~9 and
in Remark~14, van Doorn and Tao propose the first threshold
below, based on the numerical data. Admissibility is
translation invariant, so we can work on either $I_n$ or
$[1,n]$.

\begin{thm}\label{th:sharp}
We have $A(17)=R(17)$ and $A(n)>R(n)$ for every $n\ge18$.
For every $n\ge25$ there is a prime $p$ with $p^2\le n$
such that $S_n\cup\{p^2\}$ is admissible. No site of
$[1,24]\setminus S_{24}$ can be added to $S_{24}$.
\end{thm}

The example with $8\bmod9$ will take us from $18$ to $24$.
For the longer intervals the proof in
Section~\ref{sec:sharp} uses only finite congruences
and Bertrand's postulate. The same idea of an exclusion
which costs nothing drives the asymptotic lower bound.

\subsect{Saving a range of primes}
For a lower bound we may first omit one random class at
each prime square up to $n$. The mean number left is
$n\prod_{p\le\sqrt n}(1-p^{-2})$, which gives the lower
bound of \cite{VT}. We stop earlier. Suppose $p^2$ is
just above the new cutoff. There are now several integers
in each class. We exhibit a class whose \emph{entire}
progression was already removed by smaller primes.
To do this simultaneously for all larger primes, the
small classes must be left unchanged while the progression
is chosen. A covering of its indices and the Chinese
remainder theorem achieve this. The method uses the
classical construction of large gaps between squarefree
integers \cite{E66,Grim,Jiang}.

\subsect{Paying for pairs}
For an upper bound, if removing one class costs fewer
sites than expected, the earlier moduli must already
have removed many sites on that progression. The problem
on the progression is another copy of the sieve. After
using this observation twice we are again estimating a
positive error, on a much shorter interval. We pay one
unit for rounding per unordered pair of large moduli.
The remaining errors can be absorbed because the sum
of their relative weights is small. The resulting
balance is between a count of prime pairs and a tail
sum of reciprocal prime squares.

\subsect{How many patterns need to be considered?}
The largest cardinality leaves open how many distinct
supports can arise. Call an admissible $J\subseteq I_n$
\emph{maximal} if no site can be added while preserving
admissibility. For such a $J$, put
\[
 s(J)=\operatorname{dens}\{a\ge1:
           \{j\in I_n:\mu(a+j)\ne0\}=J\}.
\]
The density is the limit of the proportion of starting
points up to $X$, with $n$ fixed as $X\to\infty$.

\begin{thm}\label{th:patterns}
Let $C(n)$ be the number of maximal admissible sets,
and $L(n)=\max_J\log(1/s(J))$ over these sets. Write
$y=\sqrt{2\rho n\loglog n/\log n}$. Then
\begin{align*}
 (\sqrt2-o(1))y&\le \log C(n)\le (2+o(1))y,\\
 (2\sqrt2-o(1))y&\le L(n)\le(3+o(1))y .
\end{align*}
If $d_n$ denotes the density of starting points for either
one of the two signed maxima in~\eqref{eq:maximum}, then
\[
  A(n)\log 2\le \log(1/d_n)
           \le A(n)\log 2+(3+o(1))y .
\]
\end{thm}

The two signed maxima have equal densities. No bound for
the first occurrence is implied. All logarithms are natural.
The results for squarefree positions follow from the more
general sieve statements below. The proof of
Theorem~\ref{th:patterns} counts many coverings of the same
short progression and uses the probability of a long run
of exclusions in a random sieve.

\subsect{Keeping the sites already present}
Let $g(n)=\sqrt{2\rho n/(\log n\loglog n)}$.
In a typical interval of length $n$, \emph{every} maximal
extension of the squarefree positions adds between
$(1-o(1))g(n)$ and $(\sqrt{2}+o(1))g(n)$ sites.
Here the density of starting points satisfying the bounds
with any fixed positive tolerance tends to one as $n$
grows. We give a stronger probability statement in
Theorem~\ref{th:typical}. At the particular starting
point $1$ we prove a lower bound $(1-o(1))g(n)$ for
the largest extension, and relate its size to the first
squarefree representative of residue classes modulo prime
squares in Section~\ref{sec:initial}.

For a prescribed set of nonzero sites we will also ask
for the frequency when \emph{all other sites must vanish}.
Section~\ref{sec:words} compares this probability with
that of a gap of shorter length. Section~\ref{sec:signs}
applies the comparison to complete M\"obius words and
examines which binary words are rarest when only $+1$
is recorded.

\section{Statements for a general sieve}\label{sec:setting}

Let $\cB$ be an infinite set of pairwise coprime integers
greater than one. Put
\[
 N(x)=\#\{b\in\cB:b\le x\}.
\]
Throughout the general argument assume that there is an
$\alpha\in(0,1)$ such that for every $v>0$,
\begin{equation}\label{eq:rv}
               N(vx)/N(x)\longrightarrow v^\alpha .
\end{equation}
From here on letters indexing moduli, including those in
unrestricted sums and products, range over $\cB$. Write
\[
 V(x)=\prod_{b\le x}(1-1/b),\qquad
             \rho=\prod_b(1-1/b)>0 .
\]
The definitions of admissibility, $A$, $C$ and $L$ use
all $b\in\cB$ in place of prime squares. In defining the
frequency $s(J)$ we replace squarefree numbers by integers
divisible by no member of $\cB$. In particular $\rho$ now
depends on the family.

\subsect{The relevant scales}
For large $n$ put
\begin{equation}\label{eq:scales}
 P=\frac{\rho}{\alpha}\frac{n\loglog n}{\log n},\qquad
 Q=(1-\alpha)P,\qquad H=N(P)\log n .
\end{equation}
Let $z=z(n)$ be the least real $x\ge1$ with $xN(x)\ge\rho n$.
The parameter $z$ balances the cost of pairs with the savings
from the tail. The cutoff $P$ is much larger. It is where
the modulus needed to cover a progression of length $n/P$
is about $P$ on a logarithmic scale. The probability of seeing
such a covering by chance leads to $Q$.

\begin{thm}\label{th:general}
Under~\eqref{eq:rv}, as $n\to\infty$,
\begin{align}
 A(n)-\rho n
   &\ge\left(\frac{\alpha}{1-\alpha}-o(1)\right)
                       \frac{\rho n N(P)}P,\label{eq:glo}\\
 A(n)-\rho n
   &\le\left(\frac{1+\alpha}{2(1-\alpha)}+o(1)\right)
                       N(z)^2,\label{eq:ghi}\\
 \big((1-\alpha)^\alpha-o(1)\big)H
   &\le \log C(n)\le(1+o(1))H,\label{eq:gC}\\
 \big((1-\alpha)^{\alpha-1}-o(1)\big)H
   &\le L(n)\le(1+\alpha+o(1))H.\label{eq:gL}
\end{align}
Every maximal admissible set $J$ has positive frequency
\begin{equation}\label{eq:product}
       s(J)=\res(J):=\prod_b
                 \left(1-\frac{\card{J\bmod b}}{b}\right).
\end{equation}
\end{thm}

For prime powers the pattern density goes back to Mirsky
\cite{Mir}. We recall the short argument for the version
needed here.

\begin{proof}[Proof of~\eqref{eq:product}]
The set of starts $a$ making all $a+j$, $j\in J$, free
of the first finitely many moduli has density the corresponding
finite product by the Chinese remainder theorem. At starts
$a\le X$ the number of exceptions due to some $b>w$ is
at most
\[
             \card J(X+n)\sum_{b>w}\frac1b.
\]
Let $X\to\infty$ and then $w\to\infty$. The infinite product
is positive for each admissible $J$ by the convergence proved
below. If $J$ is maximal, every other site must already be
excluded since any set of free positions is admissible.
\end{proof}

Thus $\res(J)$ is the density of simultaneous survival
for any admissible $J$, even when more sites may survive.
Since this product decreases under inclusion, $L(n)$ is
also the maximum of $-\log\res(J)$ over all admissible sets.

\subsect{Extending a set of survivors}
One draw of residues $(a_b)_{b\in\cB}$, independent and
uniform at their respective moduli, defines the sets
\[
 I(n)=\{i\in I_n:i\not\equiv a_b\bmod b\ \text{for all }b\}
\]
for all lengths at once. For fixed $n$ this law is the
limiting distribution of the free positions in a translated
interval. Indeed~\eqref{eq:product} for simultaneous survival
applies to each subset, and inclusion-exclusion gives the
claim. Define
\begin{equation}\label{eq:G}
 \tau(x)=\sum_{b>x}\frac1b,\qquad
 G=G(n)=\rho n\tau(P)
            \sim \frac{\alpha}{1-\alpha}\frac{\rho nN(P)}P .
\end{equation}

\begin{thm}\label{th:typical}
Assume~\eqref{eq:rv}. Almost surely, as $n\to\infty$,
\begin{equation}\label{eq:every}
 (1-o(1))G\le\card J-\card{I(n)}
               \le\big((1-\alpha)^{\alpha-1}+o(1)\big)G
\end{equation}
uniformly over all inclusion-maximal admissible sets
$J\subseteq I_n$ containing $I(n)$. The bounds also hold
with $\rho n$ in place of $\card{I(n)}$ almost surely.
\end{thm}

For example, in the case of the squares we can thus
bound the size of every maximal extension of the random
set itself between $\rho n+(1-o(1))g(n)$ and
$\rho n+(\sqrt2+o(1))g(n)$.
Section~\ref{sec:typical} proves the theorem. Its two
constants come from the cutoffs $P$ and $Q$ respectively.
For the nonrandom set of free positions in $[1,n]$ the
largest gain is at least $(1-o(1))G$ by
Theorem~\ref{th:initial} below.

\subsect{Consequences for powers}
For the $r$th powers of the primes with fixed integer
$r\ge2$, the prime number theorem gives
\[
 N(x)\sim\frac{r x^{1/r}}{\log x},\qquad
 \alpha=1/r,\qquad \rho=1/\zeta(r).
\]
From $zN(z)\sim\rho n$ we get
\[
 z\sim\left(\frac{\rho n\log n}{r+1}\right)^{r/(r+1)},\qquad
 H\sim r\left(\frac{r\rho n\loglog n}{\log n}\right)^{1/r}.
\]
Consequently
\begin{align*}
 A(n)-\rho n&\ge
 \left(\frac{(r\rho)^{1/r}}{r-1}-o(1)\right)
 \frac{n^{1/r}}{(\log n)^{1/r}(\loglog n)^{1-1/r}},\\
 A(n)-\rho n&\le
 \left(\frac{r+1}{2(r-1)}((r+1)^r\rho)^{2/(r+1)}+o(1)\right)
 \left(\frac{n}{(\log n)^r}\right)^{2/(r+1)}.
\end{align*}
At $r=2$ these are~\eqref{eq:lo} and~\eqref{eq:hi},
and $H\sim2y$ gives the two pattern estimates in
Theorem~\ref{th:patterns}. Also $G\sim g(n)$ and the
upper constant in~\eqref{eq:every} is $\sqrt2$.

\subsect{Elementary consequences of regular variation}
We record the estimates we will use in order to make the
uniformities clear. The convergence in~\eqref{eq:rv} is
uniform for $v$ in compact subintervals of $(0,\infty)$,
by monotonicity and subdivision. In particular for $0<u<v$
and continuous $g$ on $[u,v]$,
\begin{equation}\label{eq:ann}
 \frac1{N(x)}\sum_{ux<b\le vx}g(b/x)
             \ \longrightarrow\ \int_u^v g(t)\alpha t^{\alpha-1}\dd t .
\end{equation}
This follows first for step functions and then by uniform
approximation.

Let $M$ be a positive nondecreasing function on $[1,\infty)$
satisfying the same ratio limit with index $\gamma>0$.
For $0<\delta<\gamma$ and $x\ge y\ge1$ we have
\begin{equation}\label{eq:dyadic}
 (x/y)^{\gamma-\delta}\ll_\delta M(x)/M(y)
                    \ll_\delta (x/y)^{\gamma+\delta}.
\end{equation}
Indeed, compare $M(2t)/M(t)$ with $2^{\gamma\pm\delta}$
and multiply along successive doublings, absorbing the
bounded initial range. Constants may depend on the function.
Apply this to $\max(1,N)$ to obtain $N(x)=x^{\alpha+o(1)}$,
$\sum_b b^{-\beta}<\infty$ for $\beta>\alpha$, and
\begin{equation}\label{eq:tail}
 \sum_{b>x}\frac1b\sim\frac{\alpha}{1-\alpha}\frac{N(x)}x,
 \qquad
 V(x)-\rho\sim\rho\sum_{b>x}\frac1b .
\end{equation}
For the first equivalence in~\eqref{eq:tail} use
\eqref{eq:ann} with $g(t)=1/t$ above $1$ and bound
the tails on dyadic ranges by~\eqref{eq:dyadic} with
$\alpha+\delta<1$. The second follows by taking logarithms.
Also
\begin{equation}\label{eq:theta}
 \sum_{b\le x}\log b\sim N(x)\log x,\qquad
       \log b_j=(1/\alpha+o(1))\log j
\end{equation}
where $b_j$ is the $j$th modulus. For the first relation,
retain $ux<b\le x$ and let $u\downarrow0$. For the second,
use $N(b_j)=j$.

Finally $zN(z)\sim\rho n$ since a jump of $N$ has size
one. For fixed $v>0$, comparing $xN(x)$ at $x=c z(n)$
with $\rho vn$ for constants $c$ on each side of
$v^{1/(1+\alpha)}$ gives
\[
 z(vn)/z(n)\to v^{1/(1+\alpha)} .
\]
Here $z$ is defined in the same way for real arguments.
Thus $M(n)=N(z(n))^2$ satisfies~\eqref{eq:dyadic}
with $\gamma=2\alpha/(1+\alpha)>\alpha$. This strict
inequality is the one needed for the upper bound.

\section{Missing classes that cost no sites}\label{sec:cover}

To keep a large admissible set we would like to stop the
sieve early. Let $S\subseteq\cB$ be finite and, for arbitrary
residues $a_d$, write
\[
 B(n,S,a)=\{i\in I_n:i\not\equiv a_d\bmod d
                                      \text{ for every }d\in S\}.
\]
For a larger modulus $b$ we seek an $h\in I_b$ such that
each $h+jb$ in $I_n$ is excluded by $S$. An auxiliary
cover of $I_k$ by $S$ means a vector $c$ of residues
modulo the $d\in S$ such that every $j\in I_k$ satisfies
$j\equiv c_d\bmod d$ for some $d\in S$. This cover
is free to differ from the actual choices $a_d$.

\begin{lem}\label{lem:transport}
Let $D=\prod_{d\in S}d$ and $n\le kb$. For $b\in\cB
\setminus S$, let $\mathcal T$ be a family of distinct
covers of $I_k$ by $S$. For any $a$, at least
\[
                 \card{\mathcal T}\left\lfloor b/D\right\rfloor
\]
classes modulo $b$ are absent from $B(n,S,a)$.
\end{lem}

\begin{proof}
For each $c\in\mathcal T$ solve the simultaneous congruences
\begin{equation}\label{eq:cong}
               h\equiv a_d-b c_d\bmod d\qquad(d\in S).
\end{equation}
The solutions form one class modulo $D$. Distinct covers
give distinct classes since $b$ is invertible modulo every
$d\in S$. Each class has at least $\lfloor b/D\rfloor$
representatives in $I_b$. If $h+jb\in I_n$ with such a
representative $h$, then $j\in I_k$ and the modulus covering
$j$ excludes $h+jb$.
\end{proof}

For example let $S=\{4,9\}$, $b=49$ and $a_4=a_9=0$.
To rule out $h$ and $h+49$ one can take $h\equiv0\bmod4$
and $h\equiv-49\bmod9$, hence $h=32$ works.
Reversing the assignment gives $h=27$. In larger examples
the number of assignments matters for estimating frequencies.

\begin{lem}\label{lem:many}
For each $k$ one can choose $S=S_k$ and a family
$\mathcal T_k$ of covers of $I_k$ by $S_k$ such that,
as $k\to\infty$,
\begin{align}
 \log D_k&=(\rho/\alpha+o(1))k\log k,\qquad
                       D_k=\prod_{d\in S_k}d,\label{eq:moduli}\\
 \log\card{\mathcal T_k}&=(\rho+o(1))k\log k.\label{eq:perm}
\end{align}
Each modulus used is at most $k^{1/\alpha+o(1)}$.
\end{lem}

\begin{proof}
Choose $w=w(k)\to\infty$ so slowly that $W=\prod_{d\le w}d$
is $o(k)$, with $w\le k$. First use class zero for every
$d\le w$. By counting full periods the number $m$ of
remaining indices is
\[
                   k V(w)+O(W)=(\rho+o(1))k .
\]
Take the next $m$ moduli strictly above $k$, one per
remaining index. Every bijection gives a cover and the
$m!$ vectors are distinct since these moduli exceed $k$.
This proves~\eqref{eq:perm}. The largest index used is
$N(k)+m=(\rho+o(1))k$. By~\eqref{eq:theta}, the logarithm
of the product of these $m$ moduli is
$(\rho/\alpha+o(1))k\log k$. The small moduli cost only
$\log W=O(\log k)$. For bounded $k$ one may simply use
$k$ distinct moduli larger than $k$.
\end{proof}

The size of a covering modulus in the prime-power case
also appears in Jiang \cite[Proposition~5.1]{Jiang}.
The permutations in~\eqref{eq:perm} are related to the
assignments in \cite[Appendix~1]{Grim} and
\cite[Sections~4 and~5]{Jiang}. The feature of
Lemma~\ref{lem:transport} we will use is that it counts
missing classes \emph{for every choice} of the earlier
exclusions. In particular we can choose the earlier classes
by averaging.

\begin{proof}[Proof of~\eqref{eq:glo} and the upper bound in~\eqref{eq:gC}]
Fix $\eta>0$ and put $x=(1+\eta)P$. For large $n$ the
set $B(n,\{d:d\le x\},a)$ is admissible for every $a$.
Indeed take $k=\lceil n/x\rceil$. Then
\[
  (\rho/\alpha)k\log k\sim(\log n)/(1+\eta),
      \qquad D_k\le x .
\]
In particular $S_k$ lies among the moduli already used.
For every $b>x$, Lemma~\ref{lem:transport} supplies a
missing class modulo $b$, with the earlier choices held fixed.

Independent uniform choices for $a_d$ give mean size $nV(x)$.
So $A(n)-\rho n\ge n(V(x)-\rho)$. Use~\eqref{eq:tail},
then~\eqref{eq:rv} and finally let $\eta\downarrow0$ to
obtain~\eqref{eq:glo}. Alternatively one can always remove
a least populated class, retaining at least $nV(x)$ sites.

Every maximal admissible set arises in this construction.
Choose for each $d\le x$ any class missing from the set.
The resulting admissible set contains the original one,
so maximality forces equality. Thus
\[
              \log C(n)\le\sum_{d\le x}\log d
                 \sim (1+\eta)^\alpha H
\]
by~\eqref{eq:theta}. Again let $\eta\downarrow0$.
\end{proof}

\section{Why the two thresholds differ}\label{sec:sharp}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
In $[1,17]$ there are twelve squarefree integers. Omitting
one class modulo $4$ costs at least four positions. If it
costs exactly four, the class cannot be $1\bmod4$. The
only class modulo $9$ represented just once is represented
by $9$, which is still present. In each other class the
two representatives differ by $9$ and so cannot both have
been removed. One more site must therefore go, proving
$A(17)=12$.

In $[1,n]$ with $18\le n\le24$, omit $0\bmod4$ and
$8\bmod9$. Beyond the multiples of four we lose just $17$,
whereas the squarefree set loses $9$ and $18$. No larger
prime square intervenes. This gains one position. At
$n=24$ the squarefree integers already occupy all the
nonzero classes modulo both $4$ and $9$. For the latter
use $1,2,3,13,5,6,7,17$. Every possible addition would
fill the last class modulo at least one of these squares.

For $n\ge25$ we will add just one prime square $p^2$.
This preserves the missing zero class at every other
prime square. We only need a nonzero class modulo $p^2$
without squarefree representatives. For odd $p$,
\begin{equation}\label{eq:range}
                 p^2\le n<2p^2-1
\end{equation}
suffices. Indeed the sole representative $p^2-1$ of its
class is a multiple of four. This covers $25$ through $48$.
For $49\le n\le120$, take $p=7$ and use the class $32\bmod49$
from Section~\ref{sec:cover}. Its only possible representatives
are $32$ and $81$. The intervals~\eqref{eq:range} for
\[
       p=11,\ 13,\ 17,\ 23,\ 31,\ 43,\ 59,\ 83,\ 113,\ 157
\]
cover all remaining lengths below $211^2$, as the next
square in the list, including $211^2$, is always at most
$2p^2-1$.

For $n\ge211^2$, let $p$ be the largest prime up to
$\sqrt n$. Then $n<4p^2$ by Bertrand's postulate. Set
$(d_0,d_1,d_2,d_3)=(4,9,25,49)$ and choose
\[
       0\le h<44100,\qquad h\equiv-jp^2\bmod d_j
                    \quad(0\le j<4).
\]
The four moduli are coprime in pairs, with product $44100$,
so this is possible. We have $h<p^2$ and $h\ne0$ by the
condition with $j=1$. Each representative in $[1,n]$
of this class modulo $p^2$ is divisible by one of the
$d_j$. This permits the addition and completes the proof.
\end{proof}

\section{A bound by two successive removals}\label{sec:upper}

We keep the sign of the error when adding a modulus.
For finite $S\subseteq\cB$ define
\[
 v(S)=\prod_{d\in S}(1-1/d),\qquad
 E(n,S,a)=\card{B(n,S,a)}-n v(S),\qquad
 F(n)=\sup_{S,a}E(n,S,a).
\]
The empty set gives $0\le F(n)\le n$ and $F(0)=0$.
Here $S$ can have holes. Restricting the supremum to
initial segments is unnecessary.

\begin{lem}\label{lem:step}
For $d\in\cB\setminus S$, there are phases $a'$ on $S$
such that
\begin{equation}\label{eq:step}
 \abs{E(n,S\cup\{d\},a)-E(n,S,a)
             + E(\lfloor n/d\rfloor,S,a')}\le1 .
\end{equation}
In particular $|E(n,S,a)|\le2^{|S|}-1$.
\end{lem}

\begin{proof}
Write $u\in I_d$ for the representative of $a_d$ and
$m=\lfloor n/d\rfloor$. The sites in its class have
the form $u+jd$ for $j\in I_m$, possibly with one further
site for $j=m$. For $q\in S$ the condition
$u+jd\equiv a_q\bmod q$ excludes a single class $a'_q$
of $j$, by coprimality. The exact number of removed sites
is therefore $\card{B(m,S,a')}+\delta$ with $\delta\in\{0,1\}$.
The expression inside the absolute value is
\[
                 (n/d-m)v(S)-\delta.
\]
Both terms in this difference belong to $[0,1]$. This gives
one unit of error, including the case $m=0$. Induction
on $|S|$, starting with zero error, proves the last assertion.
\end{proof}

\begin{prop}\label{prop:pair}
For disjoint finite $S,T\subseteq\cB$, put $s=\card S$
and $t=\card T$. Then for every choice of phases
\begin{equation}\label{eq:rec}
 E(n,S\cup T,a)\le
  (t+1)2^s-1+\binom{t}{2}
   +\sum_{d\in T}\sum_{\substack{q\in T\\ q<d}}
                             F\left(\left\lfloor\frac n{dq}\right\rfloor\right).
\end{equation}
\end{prop}

\begin{proof}
Start at $S$, then add the members of $T$ in increasing
order. At length $m$, summing the lower sides of
\eqref{eq:step} gives for every $U\subseteq T$ and all phases $c$
\[
 -E(m,S\cup U,c)
   \le 2^s-1+\sum_{q\in U}\big(1+F(\lfloor m/q\rfloor)\big).
\]
Now sum the upper sides of~\eqref{eq:step} at length $n$.
Each $d\in T$ costs at most one plus a deficit on length
$\lfloor n/d\rfloor$ with $U=\{q\in T:q<d\}$.
Apply the previous bound to each of these deficits. The
two floors give $\lfloor n/(dq)\rfloor$ exactly. Every
unordered pair is charged once.
\end{proof}

There is no reason to expect a useful uniform bound for
the absolute error over all finite sets of moduli. One
can use $n$ very large moduli to remove all sites of $I_n$.
The deficit in the proof is used only at a specified
cutoff. Taking a supremum of the positive errors retains
this information in the pair count.

\begin{proof}[Proof of~\eqref{eq:ghi}]
Use the function $M(n)=N(z(n))^2$ from
Section~\ref{sec:setting} for $n\ge1$, and put $M(0)=0$.
Choose $\beta$ with
\[
              \alpha<\beta<2\alpha/(1+\alpha).
\]
For a fixed $w$ and $n$ sufficiently large that $z=z(n)>w$,
we have
\begin{equation}\label{eq:contraction}
 \sum_{w<q<d\le z}
       M\left(\left\lfloor n/(dq)\right\rfloor\right)
       \le \theta_w M(n),\qquad
 \theta_w=C_\beta\left(\sum_{d>w}d^{-\beta}\right)^2\to0 .
\end{equation}
This follows from~\eqref{eq:dyadic}, with zero arguments
giving no contribution.

First we prove $F(n)\le K M(n)$ with some fixed $K$.
For any finite family $W$ keep only its members up to
$z$, splitting them at $w$ into $S$ and $T$ respectively.
Dropping all larger moduli can only increase the count,
so
\[
 E(n,W,a)\le E(n,S\cup T,a)+n\sum_{d>z}d^{-1}.
\]
The last term is $O(M(n))$ by~\eqref{eq:tail} and
$zN(z)\sim\rho n$. All terms outside the double sum
in~\eqref{eq:rec} are $O_w(M(n))$, since $s\le N(w)$
and $t\le N(z)$. Thus if $F(j)\le K M(j)$ for all
$j<n$, then
\[
              F(n)\le(C_w+K\theta_w)M(n).
\]
Fix $w$ with $\theta_w<1/2$ and take $K$ large enough
for the initial range and for $K\ge2C_w$. Strong induction
gives the claim.

Return to an admissible set, choose a missing class at
each modulus up to $z$, and use this full initial segment
in~\eqref{eq:rec}. The tail cost is now
\[
            n(V(z)-\rho)\sim
                       \frac{\alpha}{1-\alpha}M(n).
\]
For any fixed $w$, the first two terms $(t+1)2^s-1$
are $o(M(n))$, while $\binom t2\le M(n)/2$. We may
use the same $K$ in the double sum regardless of $w$,
as the induction has already been completed. Hence
\[
 \limsup_{n\to\infty}\frac{A(n)-\rho n}{M(n)}
     \le\frac12+\frac{\alpha}{1-\alpha}+K\theta_w .
\]
Letting $w\to\infty$ gives~\eqref{eq:ghi}.
\end{proof}

\section{The number and the cost of maximal patterns}\label{sec:pattern}

Choose $a_b$ independently and uniformly modulo $b$, for
all $b\in\cB$. Let $I$ be the random set of sites of
$I_n$ avoiding these classes. Then $\res(J)=\pr(J\subseteq I)$.
Write $\Delta_k$ for the probability that no site of $I_k$
survives the same random sieve. We will use
\begin{equation}\label{eq:gap}
        -\log\Delta_k\sim(1/\alpha-1)\rho k\log k .
\end{equation}
This is the zero-survivor case of Grimmett
\cite[Theorem~3, equation (2.4)]{Grim}, under the regular
variation assumption. For powers of primes, Jiang
\cite[Theorem~1.1]{Jiang} determines two further terms.
For further terms in the lattice problem and in the
one-dimensional gap law with endpoints, see Cellarosi
\cite[Theorems~1.7 and~1.11]{Cell}. We give a short proof of the precision needed here.

\begin{proof}[Proof of~\eqref{eq:gap}]
With the moduli of Lemma~\ref{lem:many}, the probability
of a covering is at least $\card{\mathcal T_k}/D_k$.
For the opposite inequality sieve first by all $b\le k$.
Uniformly in their phases there are $(\rho+o(1))k$
survivors. Indeed the moduli up to fixed $w$ leave
$kV(w)+O_w(1)$ sites and those between $w$ and $k$
remove at most $k\sum_{b>w}1/b+N(k)$ more. Let $k$
and then $w$ tend to infinity.

Take $x=k^{1/\alpha-\delta}$ for a small fixed
$\delta>0$ with $x>k$. The moduli in $(k,x]$ remove
at most $N(x)=o(k)$ sites. Condition on all phases
up to $x$. The remaining $m=(\rho+o(1))k$ sites need
distinct moduli larger than $x$. The union bound over
injections into these moduli gives at most
\[
       \left(\sum_{b>x}1/b\right)^m
     = k^{-((1-\alpha)(1/\alpha-\delta)+o(1))m}
\]
by~\eqref{eq:tail}. Let $\delta\downarrow0$.
\end{proof}

\subsect{Recovering excluded classes}
For $b\in\cB$ write $t_b=\lfloor n/b\rfloor$. Each
residue class modulo $b$ contains at least $t_b$ sites.
After conditioning on $a_b$, fix a different class.
Parametrizing its progression as in Lemma~\ref{lem:step}
gives again independent uniform exclusions at all the
other moduli, because multiplication by $b$ permutes
their residue classes. The probability of losing this
whole progression is at most $\Delta_{t_b}$, as adding
one more independent exclusion at $b$ only helps to cover.
Consequently
\begin{equation}\label{eq:miss}
 \pr(\card{I\bmod b}\le b-2)\le b\Delta_{t_b},\qquad
     \E\left(1-\frac{\card{I\bmod b}}{b}\right)
                   \le1/b+\Delta_{t_b}.
\end{equation}

\begin{proof}[Lower bound in~\eqref{eq:gC}]
Choose a deterministic maximal extension $J$ of $I$,
for example by adding sites in increasing order whenever
allowed. If there was a unique missing class modulo $b$
it is still missing from $J$, and it reveals $a_b$.
By~\eqref{eq:gap} and~\eqref{eq:scales}, for every
fixed $0<\eta<1$,
\[
              \sup_{b\le(1-\eta)Q} b\Delta_{t_b}=o(1).
\]
Indeed at the right endpoint the exponent
$(1/\alpha-1)\rho t_b\log t_b$ is asymptotic to
$\log n/(1-\eta)$, and $\Delta_k$ decreases with $k$.

Let $\mathsf H$ denote Shannon entropy in nats. Since
the uniqueness of a missing class is visible from $J$,
\[
 \mathsf H(a_b\mid J)\le
 \pr(\card{J\bmod b}\le b-2)\log b=o(1)\log b
\]
uniformly in this range. For $U=(a_b)_{b\le(1-\eta)Q}$,
the entropy chain rule and initial independence give
\[
 \log C(n)\ge \mathsf H(J)\ge\mathsf H(U)-\mathsf H(U\mid J)
 \ge(1-o(1))\sum_{b\le(1-\eta)Q}\log b .
\]
Use~\eqref{eq:theta} and $Q=(1-\alpha)P$,
then let $\eta\downarrow0$.
\end{proof}

\begin{proof}[Lower bound in~\eqref{eq:gL}]
The set $I$ need not be maximal, but $-\log\res(I)\le L(n)$.
Fix $0<u<v<\infty$. Convexity of $-\log$
and~\eqref{eq:miss} give
\[
 L(n)\ge\E[-\log\res(I)]\ge
          \sum_{uQ<b\le vQ} -\log(1/b+\Delta_{t_b}).
\]
For $b/Q=t\in[u,v]$ the summand is
$(\min(1,1/t)+o(1))\log n$ uniformly, by~\eqref{eq:gap}.
Divide by $N(Q)\log n$, use~\eqref{eq:ann} and let
$u\downarrow0$, $v\to\infty$. We get
\[
 \liminf_{n\to\infty}\frac{L(n)}{N(Q)\log n}\ge
      \int_0^\infty\min(1,1/t)\alpha t^{\alpha-1}\dd t
                        =\frac1{1-\alpha}.
\]
This is the required lower bound.
\end{proof}

\begin{proof}[Upper bound in~\eqref{eq:gL}]
Let $J$ be any admissible set. At each modulus $b$
choose a missing phase $a_b$. Write
\[
               c_b=-\log(1-\card{J\bmod b}/b).
\]
For $b\le(1+\eta)P$ we use $c_b\le\log b$. The sum
over these moduli is at most $((1+\eta)^\alpha+o(1))H$.

For $(1+\eta)P<b\le n$ put $k=\lceil n/b\rceil$.
Use Lemma~\ref{lem:many} at this $k$. Uniformly on this
range $D_k\le b$ for $n$ sufficiently large. Indeed
for $k$ tending to infinity,~\eqref{eq:moduli} gives
\[
 \log D_k\le(1/(1+\eta)+o(1))\log n,\qquad \log b\sim\log n .
\]
For bounded $k$ the moduli are bounded. As $J$ is
contained in $B(n,S_k,a)$, Lemma~\ref{lem:transport}
gives
\[
 1-\card{J\bmod b}/b
   \ge\frac{\card{\mathcal T_k}\lfloor b/D_k\rfloor}{b}
   \ge\frac{\card{\mathcal T_k}}{2D_k}.
\]
It follows that $c_b\ll k\log(2k)$, and as $k\to\infty$
we have the sharper estimate
\[
      c_b\le \big((1/\alpha-1)\rho+o(1)\big)k\log k .
\]
For $b/P=t\in[1+\eta,v]$ with $v$ fixed this is at most
$((1-\alpha)/t+o(1))\log n$. For $vP<b\le n$,
bound $c_b\ll n(\loglog n)/b$. By~\eqref{eq:tail},
\[
       \limsup_{n\to\infty} H^{-1}\sum_{vP<b\le n}c_b
                                  \ll v^{\alpha-1}.
\]
The implied constant is independent of fixed $v>1+\eta$.

For $b>n$ we have $c_b=-\log(1-\card J/b)\ll n/b$,
since the least modulus forces
$\card J\le(1-1/b_1)n+1$. These terms have sum
$O(N(n))=o(H)$ by~\eqref{eq:dyadic} with
$\alpha+\delta<1$. Applying~\eqref{eq:ann}, and then
letting $v\to\infty$, gives
\[
 \limsup_{n\to\infty}\frac{L(n)}H\le
    (1+\eta)^\alpha+(1-\alpha)
              \int_{1+\eta}^\infty \alpha t^{\alpha-2}\dd t .
\]
The limit as $\eta\downarrow0$ is $1+\alpha$. This
finishes the proof of Theorem~\ref{th:general}.
\end{proof}

\section{Every maximal extension of a typical pattern}\label{sec:typical}

For the same infinite random draw as in Theorem~\ref{th:typical},
write $B_x(n)=B(n,\{b:b\le x\},a)$. Thus $B_\infty(n)=I(n)$.
The proof will compare the gain in a maximal extension
with the sites lost to the tail after stopping at $P$
or at $Q$. First we control these losses, then we bound
the effect of changing the initial classes.

\begin{lem}\label{lem:mart}
For each $\epsilon>0$, almost surely,
\[
 \sup_{1\le x\le\infty}
       \big|\card{B_x(n)}-nV(x)\big|=O(n^{\alpha/2+\epsilon}),
                      \qquad V(\infty)=\rho .
\]
\end{lem}

\begin{proof}
For the full count $Z_n=\card{I(n)}-\rho n$ we use
the moment theorem of Gorodetsky, Mangerel and Rodgers
\cite[Propositions~1.7, 1.8 and Theorem~1.10]{GMR}.
Their index hypothesis concerns the multiplicative semigroup
$\langle\cB\rangle$ generated by $\cB$, with repetitions
allowed. For each $\beta>\alpha$ its counting function
satisfies
\[
 N(x)\le \#\{d\le x:d\in\langle\cB\rangle\}
           \le x^\beta\prod_{b}(1-b^{-\beta})^{-1}
           \ll_\beta x^\beta.
\]
Thus the index is $\alpha$. For each length $n$ the law
of our count is the limit over starting points in their
definition of the moments. Hence for every fixed even
integer $l\ge2$,
\[
                        \E|Z_n|^l\le n^{l\alpha/2+o(1)}.
\]
Let $\mathcal F_x$ record the phases up to $x$. Conditional
expectation gives exactly
\[
     \E(Z_n\mid\mathcal F_x)
          =\frac{\rho}{V(x)}\big(\card{B_x(n)}-nV(x)\big)
\]
since each surviving site avoids the remaining exclusions
with probability $\rho/V(x)$. The probability that these
conditional expectations ever exceed $t$ in absolute
value is at most $t^{-l}\E|Z_n|^l$. Indeed, on the event
that the first crossing occurs at a given modulus, use
conditional Jensen and then sum over the disjoint events.
Include the initial empty list as well. The counts stabilize
as $x\to\infty$ at fixed $n$, so the limit is covered.
Take $t=n^{\alpha/2+\epsilon}$ and $l\epsilon>1$ and use
Borel--Cantelli, noting that $\rho/V(x)\ge\rho$.
\end{proof}

Since $G=n^{\alpha+o(1)}$, for any fixed $c>0$ the number
of survivors lost after a cutoff $cP$ satisfies almost surely
\begin{equation}\label{eq:loss}
 D(n,cP):=\card{B_{cP}(n)}-\card{I(n)}
          =\rho n\tau(cP)+o(G)=(c^{\alpha-1}+o(1))G
\end{equation}
by~\eqref{eq:tail} and Lemma~\ref{lem:mart}.

\subsect{Which of the small exclusions can change?}
Write $E_b(n)$ for the event that $I(n)$ misses at least
two classes modulo $b$. Fix $0<\eta<1$ and write
$u_n=(1-\eta)Q$ and $x_n=(1+\eta)P$. The number of sites
affected by changing one exclusion at $b$ in either
direction is at most $1+n/b$ in that direction. We claim
\begin{equation}\label{eq:weighted}
 U(n,u_n):=\sum_{b\le u_n}(1+n/b)\ind_{E_b(n)}
                                     =o(G)\quad\text{almost surely}.
\end{equation}
Indeed~\eqref{eq:gap} gives
$\Delta_{\lfloor n/u_n\rfloor}\le n^{-1-\delta}$ for some
$\delta>0$. By~\eqref{eq:miss}, the expected sum is
$O(N(u_n)n^{-\delta})$.

For a simultaneous estimate, put $n_j=\lfloor h^j\rfloor$
with $h>1$ so close to one that $h(1-\eta)<1$. On
$[n_j,n_{j+1}]$ use $u_{n_{j+1}}$ and the larger weights
at $n_{j+1}$, but the events at $n_j$, since each event
decreases with length. The ratio $u_{n_{j+1}}/Q(n_j)$
tends to $h(1-\eta)<1$. The same probability estimate,
possibly with smaller $\delta$, still applies. The expected
upper bound divided by $G(n_j)$ is $O(n_j^{-\delta})$,
as $G(n_j)\gg N(P(n_j))$. This is summable over $j$,
and $G(n)$ is comparable to $G(n_j)$ throughout each
range. Markov's inequality and Borel--Cantelli prove
\eqref{eq:weighted}.

\begin{proof}[Proof of Theorem~\ref{th:typical}]
Fix any maximal $J$ containing $I(n)$. Each site of
$J\setminus B_{u_n}(n)$ belongs to an initial exclusion
at a modulus $b\le u_n$ where another class is missing
from $I(n)$. Hence
\[
         \card J-\card{I(n)}\le D(n,u_n)+U(n,u_n).
\]
For a lower bound, choose any missing class of $J$ at
each $b\le x_n$. Sieving by just these classes gives $J$
itself, by the proof of~\eqref{eq:glo} and maximality.
The classes up to $u_n$ together remove at most $U(n,u_n)$
sites of $B_{u_n}(n)$.

For $u_n<b\le x_n$, any one class removes at most
$(\rho+o(1))n/b$ sites of $B_{u_n}(n)$, uniformly.
Indeed parametrize the class by its index along the
progression and keep the original exclusions only up to
a fixed $w$. They remove one class each on the indices,
so there are at most $(n/b)V(w)+O_w(1)$ survivors.
Use $n/x_n\to\infty$ and then let $w\to\infty$. Thus
\[
 \card J-\card{I(n)}\ge D(n,u_n)-U(n,u_n)
            -(\rho+o(1))n\big(\tau(u_n)-\tau(x_n)\big).
\]
By~\eqref{eq:loss} the two terms in $\rho n\tau(u_n)$
cancel. The lower bound becomes $\rho n\tau(x_n)+o(G)$,
and the upper bound is $\rho n\tau(u_n)+o(G)$.
Let $\eta$ decrease to zero through a countable sequence.
The estimates are independent of the choice of $J$.
Finally Lemma~\ref{lem:mart} permits the replacement
of $\card{I(n)}$ by $\rho n$.
\end{proof}

\section{What can be added at starting point one?}\label{sec:initial}

The almost sure assertion of Theorem~\ref{th:typical}
does not give information about the all-zero choice of
phases. On $[1,n]$ let $S_n$ denote the integers free of
all the moduli, $R(n)=\card{S_n}$ and
\[
 T(n)=\max\{\card J-R(n): S_n\subseteq J\subseteq[1,n],
                              \ J\text{ admissible}\}.
\]
We will compare this with a sum that can be read off
from $S_n$ alone. Write
\[
   E_n=\{b\le n:\card{S_n\bmod b}\le b-2\},\qquad
   W_n=\sum_{b\in E_n}\lfloor n/b\rfloor.
\]
Thus $E_n$ records the moduli where one can give up the
missing zero class. In the case of prime squares, if $H(p)$
is the largest of the least positive squarefree representatives
of the nonzero classes modulo $p^2$, then
\[
                  W_n=\sum_{\substack{p^2\le n\\ H(p)>n}}
                                               \lfloor n/p^2\rfloor .
\]

\begin{thm}\label{th:initial}
For any summable family of pairwise coprime moduli, that is,
with $\sum_b1/b<\infty$, put $c=\inf_{m\ge1}R(m)/m>0$.
Then
\begin{equation}\label{eq:finite}
                    c^2 W_n/8\le T(n)\le W_n.
\end{equation}
Under~\eqref{eq:rv} we have
\begin{equation}\label{eq:initial}
  T(n)\ge(1-o(1))G,\qquad
  (\rho/4-o(1))W_n\le T(n)\le(\rho+o(1))W_n .
\end{equation}
For the prime squares, in particular,
\begin{equation}\label{eq:initial-sq}
         (1-o(1))g(n)\le T(n)\ll n^{17/26}(\log n)^{14/13}.
\end{equation}
\end{thm}

\begin{proof}
We have $R(m)/m\to\rho$ by the product calculation for
a single site. Also $1$ is free, so $c>0$. Any added
site must be divisible by a modulus of $E_n$, giving the
upper bound in~\eqref{eq:finite}. For each $b\in E_n$
fix a nonzero class $a_b$ missed by $S_n$ and put
\[
                   D_b=\{bi:i\in S_{\lfloor n/b\rfloor}\}.
\]
These sets are disjoint, since each of their elements
is divisible by just one member of $\cB$.

Select each $b\in E_n$ independently with probability
$\theta$. Add the corresponding $D_b$, then remove the
classes $a_d$ at the selected moduli $d$. All unselected
moduli still miss zero and no point of $S_n$ is lost.
Each possible deletion from $D_b$ requires selection of
two distinct moduli since $a_b$ misses $D_b$. The expected
gain is therefore at least
\begin{equation}\label{eq:select}
 \theta\sum_{b\in E_n}\card{D_b}
       -\theta^2\sum_{d\in E_n}
             \#\{i\in\textstyle\bigcup_{b\in E_n}D_b:
                                      i\equiv a_d\bmod d\}.
\end{equation}
The first sum is at least $cW_n$, and the second is at
most $\sum_{d\in E_n}\lceil n/d\rceil\le2W_n$. Take
$\theta=c/4$ to obtain~\eqref{eq:finite}.

Suppose now that~\eqref{eq:rv} holds. Fix $\eta>0$,
set $x=(1+\eta)P$, and retain all sites avoiding the
zero classes for $b\le x$. This set is admissible by
Section~\ref{sec:cover}, translated to $[1,n]$. It
contains $S_n$ and, for every $x<b\le n$, all the
additional sites $bi$ with $i\in S_{\lfloor n/b\rfloor}$.
In particular every such $b$ is in $E_n$, and
\[
 W_n\ge\sum_{x<b\le n}\lfloor n/b\rfloor
     =n\tau(x)+O(N(n))\sim(1+\eta)^{\alpha-1}G/\rho .
\]
Here $N(n)=o(G)$ by~\eqref{eq:dyadic} with
$\alpha+\delta<1$. Replacing the floors in the sum by
$R(\lfloor n/b\rfloor)$ gives an asymptotic of
$\rho n\tau(x)$. Indeed the terms with bounded arguments
contribute only $O(N(n))$ for each fixed bound, and
$R(m)/m\to\rho$. The disjoint new sites give the first
bound of~\eqref{eq:initial} on letting $\eta\downarrow0$.

Likewise $\sum_{b\in E_n}\card{D_b}\sim\rho W_n$.
Every fixed modulus eventually has only zero missing
from $S_n$. For a fixed $d$ and nonzero residue modulo
$d$, the integers in this class avoiding the remaining
moduli have density
$d^{-1}\prod_{b\ne d}(1-1/b)>0$ by the same finite-product
and tail argument. In particular $E_n$ eventually avoids
all moduli up to any fixed $w$. All added sites, including
all the candidates in~\eqref{eq:select}, must avoid
their zero classes. In any one class modulo $b\in E_n$,
these small exclusions leave at most $(n/b)V(w)+O_w(1)$
sites. Summing this bound over $E_n$ gives at most
$(\rho+o(1))W_n$ on letting $w\to\infty$, since
$N(n)=o(W_n)$. Apply this first to the zero classes,
then to the second sum in~\eqref{eq:select} with
$\theta=1/2$. This gives both comparisons with $W_n$
in~\eqref{eq:initial}.

Finally Heath-Brown \cite[Theorem~2, p.~205]{HB}
bounds the least positive squarefree integer in
$a\bmod q$ by $O((d(q)\log q)^6 q^{13/9})$ whenever
$\gcd(a,q)$ is squarefree. Here $d(q)$ counts divisors.
For $q=p^2$ this applies to every nonzero class, so
\[
 p^2\in E_n\quad\Longrightarrow\quad
       n<H(p)\ll p^{26/9}(\log p)^6
 \quad\Longrightarrow\quad
       p\gg n^{9/26}(\log n)^{-27/13}.
\]
Summing $n/p^2$ over these primes gives the upper bound
in~\eqref{eq:initial-sq}. The lower bound is the square
case of the one already proved.
\end{proof}

In particular a bound $T(n)\ll g(n)$ for the prime
squares would be equivalent to $W_n\ll g(n)$. An estimate
on average for the latest classes would suffice.

\section{How much does a complete word cost?}\label{sec:words}

For a general admissible $J\subseteq I_n$, prescribing
simultaneous survival allows other sites to survive.
The probability $s_n(J)=\pr(I(n)=J)$ of the exact pattern
also requires every other site to disappear. This can
change the logarithm of the probability from order $H$
or less to order $n\log n$. We compare it to the cost
of an empty interval, with a reduction in length for each
prescribed survivor.

\begin{thm}\label{th:exact}
Suppose~\eqref{eq:rv} holds. Set $\Delta_0=1$ and
$k=\max(0,n-\lfloor\card J/\rho\rfloor)$. As $n\to\infty$, uniformly over
all admissible $J\subseteq I_n$,
\begin{equation}\label{eq:exact}
           \log s_n(J)=\log\Delta_k+O\big(M(n)\log(2n)\big),
             \qquad M(n)=N(z(n))^2 .
\end{equation}
In particular every such $J$ occurs with positive frequency.
For the prime squares the error in~\eqref{eq:exact} is
$O(n^{2/3}(\log n)^{-1/3})$ as $n\to\infty$.
\end{thm}

The use of distinct large moduli to cover the remaining
sites occurs in Pleasants and Huck \cite[Lemma~2]{PH}
for sparse patterns. For weighted assignments see Jiang
\cite[Sections~2--4]{Jiang} and, with protected sites,
Cellarosi \cite[Proposition~4.4]{Cell}. Here we use the
\emph{same} large moduli for both intervals. The uniform
error comes from the two-removal bound.

\begin{proof}
First consider an interval of length $l\le n$ after
sieving up to $n$. The number of survivors is
\begin{equation}\label{eq:truncated}
                         \rho l+O(M(n))
\end{equation}
uniformly in $l$ and the phases. Indeed the positive error
over $lV(n)$ is at most $F(l)\ll M(n)$ by
Section~\ref{sec:upper}. For the deficit, add the lower
sides of~\eqref{eq:step} one modulus at a time. This gives
at most
\[
          N(n)+\sum_{b\le n}F(\lfloor l/b\rfloor)
                  \ll N(n)+M(n)\sum_b b^{-\beta}\ll M(n)
\]
with $\alpha<\beta<2\alpha/(1+\alpha)$ by~\eqref{eq:dyadic}.
The change of main term costs $O(N(n))$ by~\eqref{eq:tail}.

Fix phases up to $n$ preserving all sites of a prescribed
set in this interval. Let $m$ be the number of other
survivors that we must still remove. Set
\[
 Z_j=j!\sum_{n<d_1<\cdots<d_j}\frac1{d_1\cdots d_j},
                       \qquad Z_0=1 .
\]
The conditional probability of the exact pattern lies
between
\begin{equation}\label{eq:assign}
                 Z_m\prod_{b>n}(1-n/b)\qquad\text{and}\qquad Z_m .
\end{equation}
For the upper bound, every remaining modulus can hit at
most one site. Sum over all injections of the $m$ sites
into the remaining moduli. For the lower bound require
each unused modulus to miss the whole interval. The
assignment events are now disjoint, and the additional
probability factor is at least the product in~\eqref{eq:assign}.
All factors are positive and the sum of reciprocals converges.

The negative logarithm of the product is
$O(N(n)\log(2n))$, by splitting at $2n$ and
using~\eqref{eq:tail}. Fixing just one compatible list
of phases up to $n$ has the same upper bound on its
logarithmic cost. Furthermore for $0\le j<n$ we have
\[
              \frac1{b_{N(n)+n}}\le\frac{Z_{j+1}}{Z_j}
                                     \le \tau(n).
\]
In fact the ratio is the weighted average over ordered
$j$-tuples of the sum of the reciprocals of the remaining
moduli larger than $n$. At least one of the first $n$
such moduli is unused. By~\eqref{eq:theta} a unit change
of $j$ costs only $O(\log(2n))$ in $\log Z_j$.

Apply this calculation to $J$ in $I_n$ and to the empty
set in $I_k$, in both cases sieving initially up to $n$.
By~\eqref{eq:truncated} the numbers still to remove are
$\rho n-\card J+O(M(n))$ and $\rho k+O(M(n))$. They
differ by $O(M(n))$ for \emph{every} pair of compatible
lists, including the case $k=0$ by~\eqref{eq:ghi}.
For each pattern use one such list for a lower bound
and the largest conditional probability for the upper bound.
The preceding logarithmic estimates yield~\eqref{eq:exact}.
\end{proof}

For maximal $J$ the smaller error scale in~\eqref{eq:gL}
is preferable. When a positive proportion of the sites
expected to survive are missing,~\eqref{eq:exact} transfers
lower-order terms from the gap law. The power saving in
the error comes from $2\alpha/(1+\alpha)<1$.

\section{From supports to sums of M\"obius}\label{sec:signs}

Let $\lambda(m)=(-1)^{\Omega(m)}$, where prime factors
are counted with multiplicity. For any summable family
of pairwise coprime moduli consider
\[
         f_{\cB}(m)=\lambda(m)\ind_{\{m\ \text{is free of }\cB\}}.
\]
This is $\mu(m)$ for the prime squares. For any
$J\subseteq I_n$ and signs $\sigma_j\in\pmone$, we have
\begin{equation}\label{eq:signs}
 \operatorname{dens}\{a\ge1:f_{\cB}(a+j)=\sigma_j
           \text{ for all }j\in J\}=2^{-\card J}\res(J).
\end{equation}
Indeed the event is simultaneous survival times the sign
indicators $(1+\sigma_j\lambda(a+j))/2$. If only the
moduli up to $w$ are used, the survival indicator is
periodic. Each nonconstant term in the expansion of the
sign product has mean zero against this weight, by
Vojdanovski \cite[Theorem~1]{V} with slopes one and
distinct intercepts. The constant term gives $2^{-\card J}$
times the truncated product. The upper density of the
error from omitting the other moduli is at most
$\card J\sum_{b>w}1/b$ as in Section~\ref{sec:setting}.
Let $w\to\infty$.

The same expansion with survival imposed at additional
sites, followed by inclusion-exclusion, shows that for
an exact support of positive frequency the signs on it
are independent and fair. In particular we may retain
the signs of an observed interval, enlarge its support
to any maximal admissible set, and prescribe all the
additional signs. The resulting word occurs on a set of
starts of positive density. This is an assertion of
occurrence elsewhere, with all positions in the word fixed
before taking the density.

Return to the prime squares. When $J$ is maximal, every
site outside it must vanish upon simultaneous survival
on $J$. Taking a largest admissible set and prescribing
a constant sign proves the lower bounds in~\eqref{eq:maximum}.
The reverse bounds follow since every actual support is
admissible. This proves Theorem~\ref{th:squares}.

In the notation of Montgomery's comment on OEIS A083544
\cite{OEIS}, the greatest possible size of the sift up
to $p\le\sqrt n$ is $A(n)$, by the Chinese remainder
theorem. Thus~\eqref{eq:maximum} confirms his prediction
for both signs. The comment also states a uniform
$O(\sqrt n)$ error for that sift by inclusion-exclusion.
We have not located a proof of this stronger estimate.
Direct expansion has a rounding term for each intersection,
even for products of moduli exceeding the length.
Our comparison of upper bounds uses the proved estimate
in \cite{HA}.

For any support with $\card J=A(n)$ exactly one sign
assignment gives each specified signed maximum. The
events for different supports are disjoint. Hence
\[
        d_n=2^{-A(n)}
             \sum_{\substack{J\subseteq I_n\ {\rm admissible}\\
                            \card J=A(n)}}\res(J).
\]
The sum is at most one by disjointness and at least
$\exp(-L(n))$ by retaining one summand.
Theorem~\ref{th:patterns} follows.

\subsect{Words on three letters}
Let $w\in\{-1,0,1\}^n$ have admissible support $J$. Its
natural frequency $d(w)$ in the M\"obius sequence is
$2^{-\card J}s_n(J)$ by the sign calculation.
For $m=\max(0,\rho n-\card J)$ this gives, uniformly in $w$,
\begin{equation}\label{eq:three}
 -\log d(w)=\card J\log 2+
   m\left(\log m+2\loglog m-1-2\log\frac{\pi}{2}\right)+o(n),
\end{equation}
where the parenthesis is taken to be zero for $m<3$.
Indeed Jiang \cite[Theorem~1.1]{Jiang} gives for the
gap with no endpoint conditions
\[
 -\log\Delta_k=\rho k\left(\log k+2\loglog k
                        -1-\log\frac{\pi^4}{24}\right)+o(k).
\]
Use Theorem~\ref{th:exact}, $\rho k=m+O(1)$ and
$\rho\pi^4/24=\pi^2/4$. The remainder is uniform at
scale $n$ since $k\le n$, with bounded $k$ contributing
only a bounded gap cost.

\subsect{Observing only the positive sign}
Suppose instead that we record just whether $\mu$ equals
$+1$. Given the squarefree sites, this keeps each one
independently with probability $1/2$. This is the law
of the measure of maximal entropy of the squarefree
flow studied by Peckner \cite[Section~4]{Peck}. We give
a quantitative form of the failure of its lower Gibbs
bound. See also Ku\l aga-Przymus and Lema\'nczyk
\cite[Corollary~1.8]{KL} for the qualitative result
on hereditary closures.

More generally record $\ind_{\{f_{\cB}=1\}}$ under
\eqref{eq:rv}. Let $p_n(J)$ be the frequency of the
binary word with ones exactly on $J$. Put $\ell=\log 2$
and let
\[
      D_n=\max_{J\ {\rm admissible}}
                         \{-\log p_n(J)-\rho n\ell\}.
\]
The normalization $\rho\ell$ is the entropy per site.
Indeed the number of binary words is between $2^{A(n)}$
and $C(n)2^{A(n)}$ by maximal extension. Their law has
entropy at least $\rho n\ell$ by conditioning on $I(n)$,
so both entropy rates equal $\rho\ell$ by
Theorem~\ref{th:general}.

\begin{cor}\label{cor:gibbs}
With $B_n=(A(n)-\rho n)\ell$, we have
\[
 \max\{B_n, ((1-\alpha)^{\alpha-1}-o(1))H\}
            \le D_n\le B_n+(1+\alpha+o(1))H .
\]
\end{cor}

\begin{proof}
As in the integral formula of \cite[Section~4]{Peck},
\[
              p_n(J)=\E\big[\ind_{\{J\subseteq I(n)\}}
                                             2^{-\card{I(n)}}\big].
\]
This is decreasing under inclusion and equals
$2^{-\card J}\res(J)$ at a maximal set. Consequently
\[
 D_n=\max_{J\ {\rm admissible}}\big\{
                      (\card J-\rho n)\ell-\log\res(J)\big\},
\]
since this last expression increases under inclusion.
Use a set of size $A(n)$ for the lower bound $B_n$ and
separate the maxima for the upper bound. Finally insert
the random $I(n)$ and take expectations. The linear part
has mean zero. The proof of the lower bound
in~\eqref{eq:gL} gives
$\E[-\log\res(I(n))]\ge ((1-\alpha)^{\alpha-1}-o(1))H$.
\end{proof}

\subsect{Two remaining gaps}
The logarithmic factor in the upper bound for $A(n)$
comes from the sparseness of the moduli in the count
of pairs. Further improvement may require estimating
how often the rounding errors from different pairs can
have the same sign. A different issue appears in the
frequency bounds. The construction of a missing class
for every choice of earlier phases works past $P$,
whereas the bound based on random phases already detects
the scale $Q$. The two cutoffs differ by a constant factor.

\subsect{Arithmetic input and verification}
The use of Chowla in~\eqref{eq:signs} is through
Vojdanovski's work with Codex \cite{V}. Its written proof
uses the Dirichlet case of \cite[Corollary~1.2]{OAI}.
Our earlier check of the affine input in Lean used the compact
formalization of GRH from the work of Alp\"oge with Claude
\cite{Alpoge}, as described in \cite[closing note]{Pouly}.

\clearpage
The supplementary file \texttt{ShortSieve.lean} verifies in Lean 4.35.0
the two-removal bound, an induction criterion, the reduction to a
finite cover, the multiplicity of missing classes, the lower bound
by successive choices and both sharp thresholds in Theorem~\ref{th:sharp}.
The asymptotic and probability arguments are outside that formalization.

OpenAI Codex (GPT-6) provided substantial assistance with research,
proofs, literature searches, writing, Lean code, internal review and
file preparation. No part is claimed to have been verified and
understood by a human.

\end{document}